\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{iftex}
\ifpdftex\usepackage[utf8]{inputenc}\fi
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,enumitem,microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=teal!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Vizing's Conjecture for Distance-Hereditary Graphs},
  pdfauthor={James Kurz},
  pdfkeywords={Vizing's conjecture, domination number, Cartesian product, distance-hereditary graphs, fair reception, Lean 4}}
\allowdisplaybreaks[1]
\setlist{nosep}
\newcommand{\keepblock}{\interlinepenalty=10000\relax}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cp}{\mathbin{\square}\nobreak}
\newcommand{\lean}[1]{{\upshape\nolinkurl{#1}}}
\newcommand{\code}[1]{{\upshape\texttt{#1}}}
\newcommand{\st}[1]{\mathsf{#1}}
\newcommand{\Can}{\operatorname{Can}}
\newcommand{\tb}[2]{$\st{#1}_{#2}$}
\newcommand{\tp}[2]{$\st{#1}^{+}_{#2}$}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\title[Vizing's conjecture for distance-hereditary graphs]{Vizing's Conjecture for Distance-Hereditary Graphs}
\author{James Kurz}
\email{james.kurz@gmail.com}
\thanks{Independent researcher. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. Lean~4 code and verification scripts: \url{https://github.com/jameskurz-filecoin/math}.}
\date{December 23, 2026}

\begin{document}

\begin{abstract}
Vizing's conjecture (1968) states that $\gamma(G\cp H)\ge\gamma(G)\gamma(H)$ for all finite graphs $G$ and $H$. We prove it when $H$ is distance-hereditary and $G$ is arbitrary. The proof gives more. For a set $X$ of vertices of $H$, let $\gamma_H(X)$ be the least number of vertices of $H$ whose closed neighborhoods cover $X$. Then every $X$ contains $\gamma_H(X)$ disjoint nonempty groups that form a fair reception in the sense of Bre\v{s}ar and Rall, tested against all sets of vertices of $H$. We argue by induction along the pendant and twin operations of Bandelt and Mulder. Each partial graph is summarized by one of six states, and three $6\times6$ tables, whose $108$ entries we justify in full, describe how states combine. Both statements are formalized in Lean~4 over Mathlib for the class generated by these operations and disjoint unions. That this class consists of the distance-hereditary graphs is the theorem of Bandelt and Mulder, which we cite and do not formalize. We also describe what prevents a direct extension to chordal bipartite graphs, where the corresponding question remains open.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

All graphs are finite and simple. Write $N[v]$ for the closed neighborhood of $v$ and $N[D]=\bigcup_{v\in D}N[v]$. The domination number $\gamma(G)$ is the least size of a set $D$ with $N[D]=V(G)$. In the Cartesian product $G\cp H$, two pairs are adjacent if they agree in one coordinate and are adjacent in the other. Vizing's conjecture \cite{Vizing1968} is the inequality
\begin{equation}\label{eq:vizing}
 \gamma(G\cp H)\ \ge\ \gamma(G)\,\gamma(H)\qquad\text{for all }G,H .
\end{equation}
It is open in general. The survey \cite{BresarEtAl2012} describes known cases.

A connected graph is \emph{distance-hereditary} if distances in every connected induced subgraph agree with distances in the whole graph. Bandelt and Mulder \cite{BandeltMulder1986} proved that these are exactly the graphs obtained from a single vertex by repeatedly adding a new vertex $w$ at an existing vertex $v$ in one of three ways:
\begin{itemize}[leftmargin=*]
\item \emph{pendant}: $w$ is adjacent to $v$ only;
\item \emph{true twin}: $w$ is adjacent to $v$ and to all neighbors of $v$;
\item \emph{false twin}: $v$ has at least one neighbor, and $w$ is adjacent to all neighbors of $v$ but not to $v$.
\end{itemize}
A disconnected graph is called distance-hereditary if each of its components is. Trees, cographs (which include the complete multipartite graphs), and Ptolemaic graphs are distance-hereditary.

\subsection*{Fair reception}
For $X\subseteq V(H)$ let $\gamma_H(X)$ be the least size of a set $D\subseteq V(H)$ with $X\subseteq N[D]$. We say that $D$ \emph{satisfies} a set $S$ if $D\cap S\ne\emptyset$ or $S\subseteq N[D]$. A family $S_1,\dots,S_n$ of nonempty sets is \emph{fair} if
\begin{equation}\label{eq:fair}
 \bigl|\{j:D\text{ satisfies }S_j\}\bigr|\ \le\ |D|\qquad\text{for every }D\subseteq V(H).
\end{equation}
Taking $D=\{x\}$ in \eqref{eq:fair} shows that a vertex $x$ lies in at most one group, so the groups of a fair family are disjoint. This is the fair reception condition of Bre\v{s}ar and Rall \cite{BresarRall2009}, written with a single count. In their form the groups are pairwise disjoint by assumption, and
\[
 \Bigl|D\setminus\bigcup_{j}S_j\Bigr|+\sum_{j:\,D\cap S_j\ne\emptyset}\bigl(|D\cap S_j|-1\bigr)\ \ge\ \ell
\]
is required whenever $D$ covers $\ell$ of the groups without meeting them. For disjoint groups the left side equals $|D|-|\{j:D\cap S_j\ne\emptyset\}|$, so the two forms agree. Bre\v{s}ar and Rall proved that a fair reception of size $n$ in $H$ gives $\gamma(G\cp H)\ge n\,\gamma(G)$ for every $G$. We recall the short proof in Proposition~\ref{prop:product}.

\begin{theorem}[\lean{Vizing.IsDistanceHereditary.good}, \lean{Vizing.vizing_distanceHereditary}]\label{thm:main}
Let $H$ be a finite distance-hereditary graph.
\begin{enumerate}[leftmargin=*,label=(\roman*)]
\item Every $X\subseteq V(H)$ contains a fair family of $\gamma_H(X)$ nonempty, pairwise disjoint groups.
\item $\gamma(G\cp H)\ge\gamma(G)\gamma(H)$ for every finite simple graph $G$.
\end{enumerate}
\end{theorem}

No fair family inside $X$ can have more than $\gamma_H(X)$ groups, because a set $D$ that covers $X$ satisfies all of them. So the family in (i) is optimal. Part (ii) is the case $X=V(H)$ combined with Proposition~\ref{prop:product}. Either graph may be empty.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize,
  area/.style={draw=black!55,fill=black!4,rounded corners=5pt},
  kept/.style={draw=blue!60!black,fill=blue!22,thick,rounded corners=3pt},
  dropped/.style={draw=black!60,fill=white,densely dashed,rounded corners=3pt},
  v/.style={circle,fill=black,inner sep=1.1pt},
  cl/.style={draw=black!60,rounded corners=2pt,inner sep=4pt,align=center,fill=white}]
\foreach \x/\rk/\cross/\name/\sub in {
  0/kept/0/{$F$}/{no cross edges},
  5.3/kept/1/{$T$}/{ports joined completely},
  10.6/dropped/1/{$P$}/{ports joined, left port kept}}{
 \begin{scope}[shift={(\x,0)}]
  \draw[area] (0,0) rectangle (1.75,1.6);
  \draw[area] (2.55,0) rectangle (4.3,1.6);
  \draw[kept] (0.95,0.25) rectangle (1.6,1.35);
  \draw[\rk] (2.7,0.25) rectangle (3.35,1.35);
  \ifnum\cross=1
   \foreach \a in {0.5,1.1} \foreach \b in {0.5,1.1} \draw[black!70] (1.27,\a)--(3.03,\b);
  \fi
  \foreach \a in {0.5,1.1}{\node[v] at (1.27,\a){};\node[v] at (3.03,\a){};}
  \node at (0.47,0.8) {$A_L$};
  \node at (3.83,0.8) {$A_R$};
  \node at (2.15,1.85) {\textbf{\name}};
  \node at (2.15,-0.3) {\sub};
 \end{scope}}
\begin{scope}[shift={(0.2,-2.45)}]
  \node[cl] (tr) at (1.2,1.15) {trees};
  \node[cl] (cm) at (1.2,0) {complete\\multipartite};
  \node[cl] (pt) at (5.2,1.15) {Ptolemaic};
  \node[cl] (co) at (5.2,0) {cographs};
  \node[cl,draw=blue!60!black,fill=blue!12,thick] (dh) at (9.7,0) {\textbf{distance-hereditary}\\(Theorem~\ref{thm:main})};
  \node[cl,densely dashed] (ch) at (9.7,1.15) {chordal \cite{AharoniSzabo2009}};
  \node[align=left] (ex) at (13.1,0) {$C_4$, $K_{2,3}$ are\\cographs, not chordal};
  \draw[->] (tr)--(pt); \draw[->] (cm)--(co); \draw[->] (pt)--(ch);
  \draw[->] (pt.south east)--(dh.north west); \draw[->] (co)--(dh);
\end{scope}
\end{tikzpicture}
\caption{Top: the three ways to join two parts (Section~\ref{sec:split}). Inner boxes are ports. Blue ports are kept in the port of the new part, and the dashed port is dropped. Bottom: inclusions among classes, from smaller to larger.}
\label{fig:nodes}
\end{figure}

\subsection*{Relation to earlier results}

\emph{Decomposable and Type~X graphs.} Barcalkin and German \cite{BarcalkinGerman1979} proved \eqref{eq:vizing} for \emph{decomposable} $H$, those whose vertex set partitions into $\gamma(H)$ cliques, and for every spanning subgraph of a decomposable graph with the same domination number. Hartnell and Rall \cite{HartnellRall1995} introduced the broader class of \emph{Type~X} graphs, which contains every Barcalkin--German graph and also satisfies \eqref{eq:vizing}. Distance-hereditary graphs need not be decomposable. In $K_{2,3}$, with parts $\{a,b\}$ and $\{1,2,3\}$, we have $\gamma=2$, but the independent vertices $1,2,3$ lie in three different cliques of any partition. The spanning-subgraph form does apply to $K_{2,3}$. Adding the edge $12$ creates no dominating vertex and gives the partition $\{a,1,2\},\{b,3\}$.

In the language of \eqref{eq:fair}, the spanning-subgraph condition says exactly that all of $V(H)$ can be partitioned into $\gamma(H)$ groups forming a fair family. Indeed, let $H'$ arise from $H$ by completing each group of a partition into $k=\gamma(H)$ groups. A set $D$ dominates $H'$ if and only if it satisfies every group. If the family is fair, then $\gamma(H')\ge k$. Conversely, if $\gamma(H')=k$ and $D$ satisfies $\ell$ groups, adding a vertex from each other group gives $|D|+k-\ell\ge k$. The groups in Theorem~\ref{thm:main} need not cover $V(H)$. An exhaustive search (\lean{scripts/dh_decomposable_check.cpp}) found such a partition for each of the $270{,}071$ connected distance-hereditary graphs on at most $11$ vertices, counted up to isomorphism. The generator applies the three operations above and keeps one graph for each value of an isomorphism-invariant hash, so the graphs it keeps are pairwise nonisomorphic. Their number for each order, ending with $220{,}676$ graphs on $11$ vertices, agrees with the exact enumeration of Chauve, Fusy and Lumbroso \cite{ChauveEtAl2017}, so none is missing. For these small graphs \eqref{eq:vizing} therefore already follows from \cite{BarcalkinGerman1979}. We do not know whether such a partition always exists. A proof would give a second route to (ii).

\emph{Chordal graphs.} Aharoni and Szab\'o \cite{AharoniSzabo2009} proved $\gamma(G\cp H)\ge\gamma(G)\,\gamma^i(H)$, where $\gamma^i(H)$ is the maximum of $\gamma_H(I)$ over independent sets $I$. This settles chordal $H$, for which $\gamma^i=\gamma$ by a theorem of Aharoni, Berger and Ziv \cite{AharoniBergerZiv2002}. The equality fails already for the four-cycle, which is distance-hereditary. An independent set in $C_4$ is contained in a pair of opposite vertices, and such a pair has a common neighbor, so $\gamma^i(C_4)=1$ while $\gamma(C_4)=2$. This route therefore does not cover distance-hereditary graphs.

\emph{Subclasses.} Trees and Ptolemaic graphs are chordal, so \cite{AharoniSzabo2009} covers them. A connected cograph with at least two vertices is a join of two graphs and has $\gamma\le2$. Every graph with $\gamma=2$ meets the spanning-subgraph condition of \cite{BarcalkinGerman1979}: add edges until every further edge would create a dominating vertex. The complement is then a forest of stars, hence bipartite. Both sides of \eqref{eq:vizing} add over components of $H$, so cographs are covered too. Krop \cite{Krop2016} gave a different proof for cographs and noted this one. For $\gamma(H)=3$ the inequality is due to Sun \cite{Sun2004}, with a second proof by Bre\v{s}ar \cite{Bresar2015}. What part (ii) adds to these results is the case of connected distance-hereditary graphs that are not chordal, have $\gamma(H)\ge4$ and, by the search above, have at least $12$ vertices.

\emph{Algorithms.} Chang, Wu, Chang and Yeh \cite{ChangEtAl2002} gave an efficient labeling algorithm for minimum dominating sets in distance-hereditary graphs. It corresponds to the upper-bound half of our argument, without the fair family.

We know of no earlier proof for the full class.

\section{Hereditary fair reception and splits}\label{sec:split}

\subsection{From fair families to products}

\begin{proposition}[Bre\v{s}ar--Rall \cite{BresarRall2009}; \lean{Vizing.FairCert.fair_bound}]\label{prop:product}
If $H$ has a fair family of $n$ groups, then $\gamma(G\cp H)\ge n\,\gamma(G)$ for every $G$.
\end{proposition}
\begin{proof}
Let $D$ be a minimum dominating set of $G\cp H$ and $D_g=\{h:(g,h)\in D\}$. Fix a group $S$. We claim that the vertices $g$ for which $D_g$ satisfies $S$ dominate $G$. If $D_g$ does not satisfy $S$, some $h\in S$ is outside $N[D_g]$. Then $(g,h)$ is dominated by some $(g',h)\in D$ with $g'$ adjacent to $g$, and $D_{g'}$ meets $S$ in $h$. So at least $\gamma(G)$ layers satisfy $S$. Summing over the groups and using \eqref{eq:fair} in each layer gives $n\,\gamma(G)\le\sum_g|D_g|=|D|$.
\end{proof}
The Lean lemma is a weighted version, stated for the library's own definition of the product. The theorem \lean{Vizing.FairCert.vizing_of_good} combines it with a cover of the same size and transfers the result to Mathlib's product.

\subsection{Definitions}
Fix a graph $H$. For $A\subseteq V(H)$ we use the following notions, which match the Lean definitions of the same name.
\begin{itemize}[leftmargin=*]
\item \code{FairIn H A X F}: $\mathcal F$ is a finite set of nonempty subsets of $X$, and every $D\subseteq A$ satisfies at most $|D|$ members of $\mathcal F$.
\item \code{Good H A}: for every $X\subseteq A$ there is a family $\mathcal F$ with \code{FairIn H A X F} such that some $D\subseteq A$ with $|D|\le|\mathcal F|$ covers $X$. Then $|\mathcal F|$ is the least number of centers in $A$ that cover $X$.
\item \code{Tight H A n}: at most $n$ centers in $A$ cover $A$, and some family of subsets of $A$ with nonnegative integer weights and a common denominator $k>0$ has total weight $kn$, while every $D\subseteq A$ satisfies weight at most $k|D|$.
\end{itemize}
\lean{Good} is hereditary in the target set $X$ while the centers range over all of $A$, and it implies \lean{Tight} with $k=1$. Part (i) of Theorem~\ref{thm:main} is \code{Good H univ}.

\begin{lemma}[\lean{Good.disj}]\label{lem:disj}
If $A\cap B=\emptyset$, there are no edges between $A$ and $B$, and \lean{Good} holds for $A$ and for $B$, then it holds for $A\cup B$.
\end{lemma}
\begin{proof}
Given $X\subseteq A\cup B$, take the families for $X\cap A$ and $X\cap B$ together, and the union of the two covers. A set $D\subseteq A\cup B$ satisfies a group inside $A$ only if $D\cap A$ does, and similarly for $B$. So $D$ satisfies at most $|D\cap A|+|D\cap B|=|D|$ groups.
\end{proof}

\subsection{Parts and links}
A \emph{part} is a pair $(A,Q)$ with $\emptyset\ne Q\subseteq A\subseteq V(H)$. We call $A$ its \emph{area} and $Q$ its \emph{port}. Let $(A_L,Q_L)$ and $(A_R,Q_R)$ be parts with $A_L\cap A_R=\emptyset$, and let $b,k\in\{0,1\}$. They are \emph{linked} with flags $b,k$ (\lean{Link}) into the part $(A,Q)$ if $A=A_L\cup A_R$, if $Q=Q_L\cup Q_R$ for $k=1$ and $Q=Q_L$ for $k=0$, and if the edges of $H$ between $A_L$ and $A_R$ are all pairs in $Q_L\times Q_R$ if $b=1$, and none if $b=0$. Three kinds of links are used (Figure~\ref{fig:nodes}): kind $F$ has $(b,k)=(0,1)$, kind $T$ has $(1,1)$, and kind $P$ has $(1,0)$.
A part is \emph{built} (\lean{Built}) if it is a \emph{leaf} $(\{x\},\{x\})$ or arises from two built parts by a link of kind $F$, $T$ or $P$.

\subsection{From sequences to parts}
In Lean, \code{IsDistanceHereditary H} says that $V(H)$ is reached by \code{Sequence H}, an inductive predicate on vertex sets of the fixed graph $H$. It contains $\emptyset$ and the singletons, and is closed under unions of two disjoint sets with no edges between them. It contains $A\cup\{w\}$ whenever it contains $A$, $v\in A$, $w\notin A$, and for some truth value $k$
\begin{equation}\label{eq:extend}
 \begin{gathered}
 w\sim y\iff(k=1\text{ and }v\sim y)\quad\text{for all }y\in A\setminus\{v\},\\
 v\sim w\quad\text{if }k=0 .
 \end{gathered}
\end{equation}
For $k=0$ this is the pendant operation. For $k=1$ it is a true twin if $v\sim w$ and a false twin otherwise. Here $v$ may have no neighbor in $A$. A false twin of such a vertex is a new isolated vertex, which a disjoint union would also produce. The lemmas \lean{Sequence.pendant}, \lean{Sequence.trueTwin} and \lean{Sequence.falseTwin} derive the three operations in their usual form.

\begin{proposition}[\lean{Bags.contract}, \lean{Sequence.expand}, \lean{Sequence.good}]\label{prop:expand}
Assume that the area of every built part is \lean{Good}. Then \code{Sequence H A} implies \code{Good H A}.
\end{proposition}
\begin{proof}
We prove a stronger statement (\lean{Sequence.expand}). Suppose that $A$ is reached by a sequence, that each $x\in A$ is assigned a built part $f(x)=(A_x,Q_x)$, that the areas $A_x$ are disjoint, and that for $x\ne y$ in $A$ the edges between $A_x$ and $A_y$ are all of $Q_x\times Q_y$ if $x\sim y$ and none otherwise. Then $\bigcup_{x\in A}A_x$ is \lean{Good}. Assigning to each $x$ the leaf $(\{x\},\{x\})$ gives the proposition.

We use induction on the sequence. The empty set is trivial, a singleton is the assumption on built parts, and a disjoint union is Lemma~\ref{lem:disj}. Suppose the last step adds $w$ to $A$ at $v$ with flag $k$. Link $f(v)$ and $f(w)$ with flags $b=[v\sim w]$ and $k$ into a part $U$. By \eqref{eq:extend}, $b=1$ if $k=0$, so the link has kind $F$, $T$ or $P$ and $U$ is built. Assign $U$ to $v$ and keep $f$ on $A\setminus\{v\}$. We check the edges between $U$ and $A_y$ for $y\in A\setminus\{v\}$. A vertex of $A_v$ is adjacent to a vertex of $A_y$ exactly when $v\sim y$ and both are in their ports. A vertex $a\in A_w$ is adjacent to $c\in A_y$ exactly when $w\sim y$, $a\in Q_w$ and $c\in Q_y$. By \eqref{eq:extend} this means $v\sim y$, $c\in Q_y$, and ($k=1$ and $a\in Q_w$), and the last condition says that $a$ lies in the port of $U$. So the assumptions hold for $A$, whose sequence is shorter, and the union of the areas has not changed.
\end{proof}

This is why Theorem~\ref{thm:main} has no hypothesis about a split tree. The tree is produced from the pendant and twin sequence during the induction, by contracting the last two vertices.

\begin{remark}[What is and is not formalized]\label{rem:boundary}
The Lean theorem is about graphs satisfying \lean{IsDistanceHereditary}, the constructive characterization by pendants, twins and disjoint unions. The equivalence with the definition by isometric induced subgraphs, and with the characterization by forbidden induced subgraphs (house, holes, domino, gem), is due to Bandelt and Mulder \cite{BandeltMulder1986}. They treat connected graphs. The general case follows by applying their theorem to each component, since every step of a sequence acts inside one component, creates an isolated vertex, or forms a disjoint union. We cite this equivalence and have not formalized it.
\end{remark}

\section{The six-state induction}\label{sec:six}

Fix $H$ and a target set $X\subseteq V(H)$. By Proposition~\ref{prop:expand} it remains to prove that the area of every built part is \lean{Good}. We attach to each built part a number $n$, an upper witness (a set of centers) and a lower witness (a list of groups). Their strength is recorded by one of six states.

\subsection{Upper witnesses}
For a part $(A,Q)$ and $i,j\in\{0,1\}$ let $\Can(n;i,j)$ be the statement that some $D\subseteq A$ with $|D|\le n$ covers $(X\cap A)\setminus Q$, meets $Q$ if $i=1$, and covers $X\cap Q$ if $j=1$. The parameter $i$ stands for \emph{emission}: a center in the port can cover vertices across a later join. Decreasing $i$ or $j$ weakens the statement. Adding one port vertex gives
\begin{equation}\label{eq:buy}
 \Can(n;i,j)\ \Longrightarrow\ \Can(n+1;1,j).
\end{equation}

\begin{lemma}[\lean{Link.pay}]\label{lem:pay}
Let the children of a link satisfy $\Can(n;i,j)$ on the left and $\Can(m;u,v)$ on the right. Then the new part satisfies $\Can(n+m;\,\cdot,\cdot)$ with the values
\[
\begin{aligned}
 F:&\ \ (i\vee u,\ j\wedge v), &\qquad
 T:&\ \ (i\vee u,\ (j\vee u)\wedge(v\vee i)),\\
 P:&\ \ (i,\ j\vee u)\quad\text{provided }v\vee i=1 .
\end{aligned}
\]
\end{lemma}
\begin{proof}
Take the union of the two center sets. Targets outside the child ports are covered. If the ports are joined, a center in one port covers the opposite port. So the left port targets are covered if $j=1$, or if $b=u=1$, and symmetrically for the right port. In kind $P$ the right port is no longer part of the port, so its targets must be covered now. This is the proviso.
\end{proof}

\subsection{Lower witnesses}
An \emph{observation} of $(A,Q)$ (\lean{Obs}) consists of sets $D,C\subseteq V(H)$ and a truth value $e$ such that every $x\in A\cap C$ lies in $N[D\cap A]$, or $e$ holds and $x\in Q$. We think of $D$ as the centers, of $C$ as a set of covered vertices, and of $e$ as \emph{help} for the port from outside the part. Put $i=1$ if $D\cap Q\ne\emptyset$ and $i=0$ otherwise, and $d=|D\cap A|$.
A set $S$ is \emph{hit} if $D\cap S\ne\emptyset$, and it \emph{scores} if it is hit or $S\subseteq C$. For a list of groups let $s$ be the number of groups that score. The \emph{slack} is $d-s$, and the list is \emph{tight} (for this observation) if $s=d$. A union $Z\cup Y$ is hit when $Z$ or $Y$ is hit, and $Z\cup Y\subseteq C$ when both $Z\subseteq C$ and $Y\subseteq C$. We use two consequences:
\begin{enumerate}[leftmargin=*,label=(U\arabic*)]
\item\label{U1} if neither $Z$ nor $Y$ is hit and one of them does not score, then $Z\cup Y$ does not score;
\item\label{U2} if $Z\cup Y$ scores and $Z$ is not hit, then $Y$ scores.
\end{enumerate}

\begin{definition}\label{def:rules}
Consider lists of $n$ subsets of $X$, and further subsets $Z,Y$ of $X$, called \emph{spares}. The list has the given property if the stated condition holds for \emph{every} observation of $(A,Q)$.
\begin{itemize}[leftmargin=*]
\item \emph{Ordinary} (\lean{plain}): $s\le d$.
\item \emph{Locked} (\lean{lock}): $s\le d$, and if $s=d$ then $i=0$.
\item \emph{Guarded} by $Z$ (\lean{guardR}): $s\le d$, and if $s=d$ then $i=0$, $Z$ is not hit, and $Z$ does not score unless $e$ holds.
\item \emph{Flexible} with spare $Z$ (\lean{flex}): $s\le d$, and if $s=d$ and $e=0$ then $Z$ is not hit, and $Z$ does not score if $i=1$.
\item \emph{Doubly guarded} by $Z,Y$ (\lean{two}): guarded by $Z$, guarded by $Y$, and if $e=0$, $d=s+1$, and at least one of ``$i=1$'', ``$Z$ is hit'', ``$Y$ is hit'' holds, then $Z$ and $Y$ do not both score.
\end{itemize}
A \emph{bonus list} (\lean{extra}) is a list of $n+1$ groups with $s\le d+1$ in every observation, and $s\le d$ if $e=0$.
\end{definition}

Clearly doubly guarded implies guarded, which implies locked, which implies ordinary, and flexible implies ordinary. Appending the spare $Z$ to a guarded list gives a bonus list, because the count grows by at most one and does not grow if $s=d$ and $e=0$.

\begin{table}[ht]
\centering\small
\caption{The six states of a part at budget $n$. A part is in a state if all witnesses in the row exist. Lists have length $n$ unless stated. The second column gives the constructor of the Lean type \lean{Win}.}
\label{tab:states}
\begin{tabularx}{\textwidth}{@{}lllp{8.2em}Y@{}}
\toprule
State & Lean & Cost $n$ & Cost $n+1$ & Lower witness\\
\midrule
$\st B$ & \lean{both} & $\Can(n;1,1)$ & & ordinary list\\
$\st I$ & \lean{emit} & $\Can(n;1,0)$ & & ordinary list; bonus list of length $n+1$\\
$\st J$ & \lean{cover} & $\Can(n;0,1)$ & & locked list\\
$\st E$ & \lean{either} & $\Can(n;1,0)$, $\Can(n;0,1)$ & & flexible list\\
$\st N$ & \lean{single} & $\Can(n;0,0)$ & $\Can(n+1;1,1)$ & guarded list\\
$\st D$ & \lean{pair} & $\Can(n;0,0)$ & $\Can(n+1;1,0)$ & doubly guarded list\\
\bottomrule
\end{tabularx}
\end{table}

\begin{lemma}[\lean{Link.split}]\label{lem:split}
Let $(D,C,e)$ be an observation of a linked part. Let $i_L,d_L$ and $i_R,d_R$ be the values of $i$ and $d$ for the children. Then $(D,C,e_L)$ and $(D,C,e_R)$ are observations of the children, where
\[
 e_L=e\vee(b\wedge i_R),\qquad e_R=(k\wedge e)\vee(b\wedge i_L),
\]
and $d=d_L+d_R$, $\ i=i_L\vee(k\wedge i_R)$.
\end{lemma}
\begin{proof}
The last two claims are immediate. Let $x\in A_L\cap C$. If $x\in N[y]$ with $y\in D\cap A_L$, there is nothing to show. If $x\in N[y]$ with $y\in D\cap A_R$, the edge $xy$ crosses, so $b=1$, $x\in Q_L$ and $y\in Q_R$. Hence $i_R=1$ and $e_L$ holds. In the remaining case $e$ holds and $x\in Q\cap A_L=Q_L$. The argument for $x\in A_R\cap C$ is the same, except that $x\in Q\cap A_R$ requires $k=1$.
\end{proof}

Explicitly,
\begin{equation}\label{eq:help}
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{\qquad}l@{}}
 F: & e_L=e, & e_R=e, & i=i_L\vee i_R;\\
 T: & e_L=e\vee i_R, & e_R=e\vee i_L, & i=i_L\vee i_R;\\
 P: & e_L=e\vee i_R, & e_R=i_L, & i=i_L.
\end{array}
\end{equation}

\subsection{Composition lemmas}
In this subsection a list for the linked part is the concatenation of a list for the left child and one for the right child, with extra groups appended where stated. Whether a group is hit or scores depends only on $D$ and $C$, which Lemma~\ref{lem:split} passes unchanged to the children. So the scores of the children add, and so do the slacks. Children with ordinary lists have slack at least $0$. So the concatenation has slack $0$ only if both children are tight, and slack $1$ only if one child is tight and the other has slack $1$. The letters (a)--(n) are used in Table~\ref{tab:trans}. Kinds $F$ and $T$ are symmetric in the two children, so for them each statement also holds with left and right exchanged.

\begin{lemma}[Concatenation]\label{lem:concat}
Statements \textup{(a)}, \textup{(b)} and \textup{(d)} hold for every kind.
\begin{enumerate}[leftmargin=*,label=(\alph*)]
\item Ordinary and ordinary give ordinary (\lean{Link.basic}).
\item Locked and locked give locked (\lean{Link.locks}).
\item In kind $P$, locked on the left and ordinary on the right give locked (\lean{Link.save}).
\item A bonus list on the left and a locked list on the right give a bonus list (\lean{Link.leftBonus}).
\item In kind $F$, a bonus list and an ordinary list give a bonus list (\lean{Link.freeBonus}).
\item In kind $P$, a locked list on the left and a bonus list on the right give an ordinary list of length $n+m+1$ (\lean{Link.rightBonus}).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is clear. In (b) and (c), slack $0$ makes both children tight. So $i_L=0$, and in (b) also $i_R=0$. Hence $i=0$. In (d) the score exceeds $d$ by at most one. Suppose $e=0$ and the left score is $d_L+1$. Then $e_L$ holds, so $i_R=1$ by Lemma~\ref{lem:split}, the locked right list is not tight, and the total is at most $d$. In (e) we have $e_L=e$, so the bonus list exceeds its cost only if $e$ holds. In (f), if the right score is $d_R+1$, then $e_R=i_L$ holds, so the left list is not tight and the total is at most $d$.
\end{proof}

\begin{lemma}[Survival: \lean{Link.keepN}, \lean{Link.keepE}, \lean{Link.keepT}]\label{lem:keep}
Spares survive as follows.
\begin{enumerate}[leftmargin=*,label=(\alph*),start=7]
\item Let the right list be locked. If the left list is guarded or flexible, then the concatenation has the same property with the same spare, for every kind. If the left list is doubly guarded, then so is the concatenation, with the same spares, in kinds $F$ and $P$.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose the total slack is $0$. Both children are tight, so $i_R=0$, $i=i_L$, and $e_L=e$. The conditions for the left child are then exactly those for the linked part. This proves the guarded and flexible cases, and the two guards in the last case.

For the double condition let $e=0$, let the slack be $1$, and suppose that $i=1$ or a spare is hit. If the left child has slack $1$, then the right child is tight, $i_R=0$, $e_L=0$ and $i=i_L$, and the double condition of the left child applies. If the left child is tight, then $i_L=0$ and neither spare is hit, so $i=1$ forces $k=1$ and $i_R=1$. The kind is $F$, so $e_L=e=0$, and by its guards the tight left child lets neither spare score.
\end{proof}

\begin{lemma}[Joins in kind $F$: \lean{Link.parallelN}, \lean{Link.parallelE}]\label{lem:parallel}
In kind $F$:
\begin{enumerate}[leftmargin=*,label=(\alph*),start=8]
\item a list guarded by $Z$ and a list guarded by $Y$ give a list doubly guarded by $Z,Y$;
\item flexible lists with spares $Z$ and $Y$ give a flexible list with spare $Z\cup Y$.
\end{enumerate}
\end{lemma}
\begin{proof}
(h) Both guards survive by (g), since guarded lists are locked. If $e=0$ and the slack is $1$, one child is tight and has no help, so its own spare does not score.

(i) Let the slack and $e$ be $0$. Both children are tight without help, so neither spare is hit. If $i=1$, some child has a center in its port, and its spare does not score. Apply \ref{U1}.
\end{proof}

\pagebreak[2]
\begin{lemma}[Pairing in kind $T$: \lean{Link.seriesT}]\label{lem:series}
In kind $T$:
\begin{enumerate}[leftmargin=*,label=(\alph*),start=10]
\item a list doubly guarded by $Z,Y$ and a list doubly guarded by $U,V$ give a list doubly guarded by $Z\cup U,\ Y\cup V$.
\end{enumerate}
\end{lemma}
\begin{proof}
If the slack is $0$, both children are tight. Then $i_L=i_R=0$ and none of $Z,Y,U,V$ is hit. If moreover $e=0$, then $e_L=e_R=0$ and none of them scores. By \ref{U1} both guards hold.

Now let $e=0$, let the slack be $1$, and suppose that $i=1$ or one of the unions is hit. Suppose also that both unions score. By symmetry let the left child be tight. Then $i_L=0$, so $e_R=0$, and $Z,Y$ are not hit. By \ref{U2} both $U$ and $V$ score. Moreover $i_R=1$ or one of $U,V$ is hit. This contradicts the double condition of the right child, which has slack $1$.
\end{proof}

\begin{lemma}[Matching spares: \lean{Link.hangE}, \lean{Link.matchE}]\label{lem:match}
Spares are joined as follows.
\begin{enumerate}[leftmargin=*,label=(\alph*),start=11]
\item In kind $P$, a list guarded by $Z$ on the left and a flexible list with spare $Y$ on the right give a list guarded by $Z\cup Y$.
\item In kinds $T$ and $P$, take a flexible list with spare $Z$ on the left and a list guarded by $Y$ on the right. Appending the group $Z\cup Y$ gives a bonus list of length $n+m+1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(k) Let the slack be $0$, so both children are tight. The left guard gives $i=i_L=0$, and $Z$ is not hit. Then $e_R=i_L=0$, so $Y$ is not hit, and $Y$ does not score if $i_R=1$. Let $e=0$. If $i_R=1$, then $Y$ does not score. If $i_R=0$, then $e_L=0$ and $Z$ does not score. Apply \ref{U1}.

(l) Appending one group raises the score by at most one. It remains to show that if $e=0$ and the children have total slack $0$, then $Z\cup Y$ does not score. The right guard gives $i_R=0$, and $Y$ is not hit. So $e_L=0$, hence $Z$ is not hit, and $Z$ does not score if $i_L=1$. If $i_L=0$, then $e_R=0$ and $Y$ does not score. Apply \ref{U1}.
\end{proof}

\begin{lemma}[Double guards in kind $P$: \lean{Link.makeE}, \lean{Link.double}]\label{lem:double}
In kind $P$ let the left list be doubly guarded by $Z,Y$.
\begin{enumerate}[leftmargin=*,label=(\alph*),start=13]
\item If the right list is guarded by $U$, appending $Z\cup U$ gives a flexible list of length $n+m+1$ with spare $Y$.
\item If the right list is doubly guarded by $U,V$, appending $Z\cup U$ and $Y\cup V$ gives a bonus list of length $n+m+2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\delta$ be the total slack of the children before anything is appended. If $\delta=0$, both children are tight. The left guards give $i_L=0$, and $Z,Y$ are not hit. So $e_R=i_L=0$, and the right guards show that the right spares neither score nor are hit. By \ref{U1} no appended group scores.

(m) By the previous paragraph the new score is at most $d$. Suppose that it equals $d$ and that $e=0$. We have to show that $Y$ is not hit, and that $Y$ does not score if $i=i_L=1$. If the left child is tight, then $i_L=0$ and $Y$ is not hit. This includes the case $\delta=0$. Otherwise $\delta=1$, the group $Z\cup U$ scores, the left child has slack $1$, and the right child is tight. Hence $i_R=0$ and $U$ is not hit. So $e_L=0$, and $Z$ scores by \ref{U2}. If $Y$ were hit, or if $i_L=1$ and $Y$ scored, then $Z$ and $Y$ would both score, contrary to the double condition on the left.

(n) If $\delta\ne1$, the new score is at most $d$. If $\delta=1$, it is at most $d+1$, and we must show that for $e=0$ the two appended groups do not both score. Suppose they do. There are two cases.

\emph{The left child is tight.} Then $i_L=0$, $e_R=0$, and $Z,Y$ are not hit, so $U$ and $V$ score by \ref{U2}. By the double condition on the right, $i_R=0$ and $U,V$ are not hit. Then $e_L=0$, so $Z$ does not score by the left guard, and $Z\cup U$ does not score by \ref{U1}, a contradiction.

\emph{The right child is tight.} Then $i_R=0$, $e_L=0$, and $U,V$ are not hit, so $Z$ and $Y$ score by \ref{U2}. By the double condition on the left, $i_L=0$ and $Z,Y$ are not hit. Then $e_R=0$, so $U$ does not score by the right guard, and $Z\cup U$ does not score by \ref{U1}, a contradiction.
\end{proof}

\subsection{Transition tables}

\begin{proposition}[\lean{Link.stepF}, \lean{Link.stepT}, \lean{Link.stepP}]\label{prop:trans}
Let two parts in states with budgets $n$ and $m$ be linked. Then the new part is in the state given by Table~\ref{tab:trans}, at budget $n+m$, or $n+m+1$ if the entry has a superscript $+$.
\end{proposition}

\begin{table}[ht]
\centering\small
\caption{Transitions. Rows give the state of the left child and columns that of the right child. A superscript $+$ adds one to the budget. Subscripts name the composition lemma that supplies the strongest lower witness needed.}
\label{tab:trans}
\setlength{\tabcolsep}{3.4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}[t]{@{}c|cccccc@{}}
$F$&$\st B$&$\st I$&$\st J$&$\st E$&$\st N$&$\st D$\\
\midrule
$\st B$&\tb Ba&\tb Ie&\tb Ba&\tb Ba&\tb Ie&\tb Ie\\
$\st I$&\tb Ie&\tb Ie&\tb Ie&\tb Ie&\tb Ie&\tb Ie\\
$\st J$&\tb Ba&\tb Ie&\tb Jb&\tb Eg&\tb Ng&\tb Dg\\
$\st E$&\tb Ba&\tb Ie&\tb Eg&\tb Ei&\tb Ie&\tb Ie\\
$\st N$&\tb Ie&\tb Ie&\tb Ng&\tb Ie&\tb Dh&\tb Dh\\
$\st D$&\tb Ie&\tb Ie&\tb Dg&\tb Ie&\tb Dh&\tb Dh\\
\end{tabular}\hfill
\begin{tabular}[t]{@{}c|cccccc@{}}
$T$&$\st B$&$\st I$&$\st J$&$\st E$&$\st N$&$\st D$\\
\midrule
$\st B$&\tb Ba&\tb Ba&\tb Ba&\tb Ba&\tb Ba&\tb Ba\\
$\st I$&\tb Ba&\tb Ba&\tb Id&\tb Ba&\tb Id&\tb Id\\
$\st J$&\tb Ba&\tb Id&\tb Jb&\tb Eg&\tb Ng&\tb Ng\\
$\st E$&\tb Ba&\tb Ba&\tb Eg&\tb Ba&\tb Il&\tb Il\\
$\st N$&\tb Ba&\tb Id&\tb Ng&\tb Il&\tb Ng&\tb Ng\\
$\st D$&\tb Ba&\tb Id&\tb Ng&\tb Il&\tb Ng&\tb Dj\\
\end{tabular}\hfill
\begin{tabular}[t]{@{}c|cccccc@{}}
$P$&$\st B$&$\st I$&$\st J$&$\st E$&$\st N$&$\st D$\\
\midrule
$\st B$&\tb Ba&\tb Ba&\tb Ba&\tb Ba&\tb Ba&\tb Ba\\
$\st I$&\tb Ba&\tb Ba&\tb Id&\tb Ba&\tb Id&\tb Id\\
$\st J$&\tb Jc&\tp Bf&\tb Jc&\tb Jc&\tp Bf&\tp Bf\\
$\st E$&\tb Ba&\tb Ba&\tb Eg&\tb Ba&\tb Il&\tb Il\\
$\st N$&\tb Jc&\tp Bf&\tb Ng&\tb Nk&\tp Bf&\tp Bf\\
$\st D$&\tb Jc&\tp Bf&\tb Dg&\tb Nk&\tp Em&\tp In\\
\end{tabular}
\end{table}

\begin{proof}
\emph{Lower witnesses.} The subscript names a lemma whose hypotheses are supplied by the two states, using the implications after Definition~\ref{def:rules}. States $\st J,\st N,\st D$ have locked lists, $\st N,\st D$ have guarded lists, and $\st I,\st N,\st D$ have bonus lists. In kinds $F$ and $T$ the lemma may have to be applied with the children exchanged. An entry $\st I$ also needs an ordinary list, from (a), or from (f) for $\st I^+$.

\emph{Upper witnesses.} We combine offers $(i,j)$ of the children by Lemma~\ref{lem:pay}. At its budget, $\st B$ offers $(1,1)$, $\st I$ offers $(1,0)$, $\st J$ offers $(0,1)$, $\st E$ offers $(1,0)$ and $(0,1)$, and $\st N$ and $\st D$ offer $(0,0)$. For one more unit, $\st N$ offers $(1,1)$, $\st J$ offers $(1,1)$ and $\st D$ offers $(1,0)$, the last two by \eqref{eq:buy}. The entries without $+$ at base cost are read off from the formulas in Lemma~\ref{lem:pay}, using whichever offer of $\st E$ is suitable, and both in turn when the result is $\st E$. The following cases involve the additional unit.
\begin{itemize}[leftmargin=*]
\item \emph{Result $\st N$}, which needs $(1,1)$ at one extra unit. In kind $F$, combine $(1,1)$ from $\st N$ with $(0,1)$ from $\st J$. In kind $T$, one child is $\st N$ or $\st J$ and offers $(1,1)$ for the extra unit, and any offer of the other child then gives $(1,1)$. In kind $P$, let a left child $\st N$ offer $(1,1)$, and for $\st D,\st E$ combine $(1,0)$ with $(1,0)$. At base cost, $\st E$ on the right offers $(0,1)$.
\item \emph{Result $\st B^+$ in kind $P$.} A left child $\st J$ or $\st N$ offers $(1,1)$ for the extra unit, and any right offer gives $(1,1)$. For $\st D,\st I$ combine $(1,0)$ with $(1,0)$.
\item \emph{Result $\st E^+$ for $\st D,\st N$ in kind $P$.} Buying on the left, $(1,0)$ with $(0,0)$ gives $(1,0)$. Buying on the right, $(0,0)$ with $(1,1)$ gives $(0,1)$.
\item \emph{Result $\st I^+$ for $\st D,\st D$ in kind $P$.} Buying on the left, $(1,0)$ with $(0,0)$ gives $(1,0)$. \qedhere
\end{itemize}
\end{proof}

\subsection{Leaves}
\begin{lemma}[\lean{atom_win}]\label{lem:leaf}
At budget $0$ the leaf $(\{x\},\{x\})$ is in state $\st N$ if $x\in X$ and $\st J$ if $x\notin X$.
\end{lemma}
\begin{proof}
The list is empty, so $s=0\le d$. It is tight only if $x\notin D$, and then $i=0$. If $x\notin X$, the empty set of centers covers $X\cap Q=\emptyset$, which gives $\Can(0;0,1)$ and state $\st J$. Let $x\in X$. The empty set gives $\Can(0;0,0)$ and $\{x\}$ gives $\Can(1;1,1)$. Take the spare $Z=\{x\}$. If the list is tight, then $D\cap\{x\}=\emptyset$, so $Z$ is not hit. If moreover $e=0$, then $x\notin C$, because $x\in C$ would require $x\in N[D\cap\{x\}]=\emptyset$. So $Z$ does not score.
\end{proof}

By Lemma~\ref{lem:leaf}, Proposition~\ref{prop:trans} and induction, every built part is in one of the six states at some budget, for every target set $X$ (\lean{Built.win}).

\subsection{Closing the root}
\begin{lemma}[\lean{finish}]\label{lem:finish}
Let $(A,Q)$ be a part with $X\subseteq A$. Suppose that some $n$ centers in $A$ cover $X$, and that a list of $n$ subsets of $X$ satisfies $s\le d$ in every observation with $e=0$. Then the list is a set of $n$ distinct nonempty groups $\mathcal F$ with \code{FairIn H A X F}.
\end{lemma}
\begin{proof}
For $D\subseteq A$, the triple $(D,N[D],0)$ is an observation in which a group scores exactly when $D$ satisfies it. So $D$ satisfies at most $|D|$ entries of the list. For $D=\emptyset$ this shows that no entry is empty. For $D=\{x\}$ it shows that $x$ lies in at most one entry, so no entry is repeated.
\end{proof}

\begin{theorem}[\lean{Built.good}]\label{thm:built}
The area of every built part is \lean{Good}.
\end{theorem}
\begin{proof}
A leaf is trivial, with $\mathcal F=\{\{x\}\}$ or $\mathcal F=\emptyset$. If the last link has kind $F$, apply induction to the children and Lemma~\ref{lem:disj}.

Suppose that the last link has kind $T$ or $P$, and let $X\subseteq A$. \lean{Good} does not refer to the port, so we may drop the right port and regard the link as one of kind $P$. By Proposition~\ref{prop:trans} the part $(A,Q_L)$ is in some state at a budget $n$. In states $\st B,\st J,\st E$ there are $n$ centers covering $X$ and an ordinary list of length $n$, and Lemma~\ref{lem:finish} applies. In states $\st I,\st N,\st D$ there are $n$ centers covering $X\setminus Q_L$. Adding any vertex of $Q_R$ covers $Q_L$ as well, so $n+1$ centers cover $X$. There is also a bonus list of length $n+1$, which satisfies $s\le d$ when $e=0$. Again Lemma~\ref{lem:finish} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorem~\ref{thm:built} and Proposition~\ref{prop:expand}, \lean{Good} holds for $V(H)$. The groups are disjoint by the remark after \eqref{eq:fair}, and their number is $\gamma_H(X)$. This is (i), and (ii) follows from Proposition~\ref{prop:product} with $X=V(H)$.
\end{proof}

With unit weights, the same family gives \code{Tight H n} on all of $V(H)$ for $n=\gamma(H)$. This is \lean{IsDistanceHereditary.tight}.

\begin{example}
Let $H=C_4$ with vertices $1,2,3,4$ in cyclic order and $X=V(H)$. The leaves are in state $\st N$ at budget $0$. The false twins $1,3$ form an $F$ link, which has state $\st D$ at budget $0$ with spares $\{1\},\{3\}$. The same holds for $2,4$, with spares $\{2\},\{4\}$. At the root the two parts are linked with kind $P$. By (n) the state is $\st I$ at budget $1$, with the bonus list $\{1,2\},\{3,4\}$. The cover uses one vertex from each side. This gives $\gamma(C_4)=2$ and the fair family $\{1,2\},\{3,4\}$.
\end{example}

\section{Twins in general, and chordal bipartite graphs}\label{sec:cb}

\subsection{Simulating a twin}
One part of the argument does not depend on the class.

\begin{lemma}[\lean{Tight.add_simulated}, \lean{Tight.trueTwin}]\label{lem:twin}
Let \code{Tight H A n} hold, let $v\in A$ and $w\notin A$, and suppose $N[w]\cap A\subseteq N[v]$. If $n$ centers in $A\cup\{w\}$ cover $A\cup\{w\}$, then \code{Tight H} holds for $A\cup\{w\}$ with the same $n$. If $w$ is a true twin of $v$ over $A$, such centers exist.
\end{lemma}
\begin{proof}
Keep the weighted family. For $D\subseteq A\cup\{w\}$ let $D'$ be obtained by replacing $w$ with $v$. Then $|D'|\le|D|$, and $D'$ satisfies every group in $A$ that $D$ satisfies. For a true twin, a center in $A$ that covers $v$ also covers $w$.
\end{proof}

For a false twin the simulation still works, but the number of centers can go up by one. Duplicating the middle vertex of a path on three vertices gives $C_4$, and $\gamma$ rises from $1$ to $2$. We do not claim that adding a false twin preserves \lean{Good} in arbitrary graphs.

\subsection{Chordal bipartite graphs}
A bipartite graph is chordal bipartite if it has no induced cycle of length at least six. Bipartite distance-hereditary graphs are chordal bipartite.

\begin{problem}
Does Theorem~\ref{thm:main}(i) hold for all chordal bipartite graphs?
\end{problem}

We do not know the answer, nor whether \eqref{eq:vizing} holds for this class. We tested $1{,}500$ random chordal bipartite graphs with $10$ to $23$ vertices and $4\le\gamma\le7$, each with the full target set and one random target set. There were no failures: all $3{,}000$ target sets had an optimal fair family. The method was to pass to an inclusion-minimal subset $T$ of the targets with the same $\gamma_H$. In $2{,}940$ cases $T$ partitioned into $\gamma_H(T)$ cliques, and such a partition is always fair. If $D$ satisfies $r$ of the $k=\gamma_H(T)$ cliques, then adding a vertex of each other clique yields a cover, so $|D|+k-r\ge k$. The other $60$ cases needed a more general partition of $T$, found by search. The sampling is biased, and this is not strong evidence for the whole class.

Two small examples show why the present proof does not extend directly (Figure~\ref{fig:cb}).

\begin{example}[No pendant and no twins]\label{ex:ladder}
The $2\times7$ ladder is chordal bipartite, since a cycle spanning at least three columns has an interior rung as a chord. It has minimum degree two and no twins, so there is no sequence to induct on. It does have an optimal fair family. Number the vertices $0,\dots,6$ in the top row and $7,\dots,13$ in the bottom row. The centers $0,4,9,13$ dominate. The four cliques $\{7\},\{3,10\},\{5,6\},\{12,13\}$ form a fair family by the argument above, once we know that these seven targets need four centers. No center covering $7$ covers another target. A center covering both $3$ and $10$ is one of these two vertices and covers no vertex in the last two columns, whose four vertices have no common center. If $3$ and $10$ are covered by different centers, neither of these reaches the last column. In both cases the six targets other than $7$ need three centers.
\end{example}

\begin{example}[External centers]\label{ex:external}
Let $H$ be the $3\times3$ grid with one corner deleted, labeled as in Figure~\ref{fig:cb}. It is made of three $4$-cycles glued along edges, so it is chordal bipartite. It contains the domino (two $4$-cycles sharing an edge) and is not distance-hereditary. Let $T=\{5,8,11,13,14\}$. No closed neighborhood contains more than two vertices of $T$, so $\gamma_H(T)\ge3$. The two-element traces are the edges of the $5$-cycle $5,11,8,14,13$. Hence every four vertices of $T$ are covered by two centers, and $T$ is minimal. The induced graph $H[T]$ consists of two edges and an isolated vertex, so it is distance-hereditary. But center $0$ covers $8$ and $14$, and no single vertex of $T$ does. Applying Theorem~\ref{thm:main} to $H[T]$ gives a family tested only against centers in $T$, which is not enough in general. Here the cliques $\{5,11\},\{13,14\},\{8\}$ are fair in $H$, by the argument above.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\scriptsize,scale=0.95,
  p/.style={circle,draw=black!70,fill=white,inner sep=0pt,minimum size=14pt},
  t/.style={p,fill=blue!22,draw=blue!60!black},
  g/.style={draw=blue!60!black,line width=2.2pt}]
\foreach \c in {0,...,5}{\draw (\c*1.2,1.2)--(\c*1.2+1.2,1.2);\draw (\c*1.2,0)--(\c*1.2+1.2,0);}
\foreach \c in {0,...,6}\draw (\c*1.2,0)--(\c*1.2,1.2);
\draw[g] (3.6,0)--(3.6,1.2); \draw[g] (6,1.2)--(7.2,1.2); \draw[g] (6,0)--(7.2,0);
\foreach \c/\s in {0/p,1/p,2/p,3/t,4/p,5/t,6/t}\node[\s] at (\c*1.2,1.2){$\c$};
\foreach \c/\n/\s in {0/7/t,1/8/p,2/9/p,3/10/t,4/11/p,5/12/t,6/13/t}\node[\s] at (\c*1.2,0){$\n$};
\begin{scope}[shift={(10,-0.6)}]
 \draw (0,1.2)--(2.4,1.2) (0,2.4)--(2.4,2.4) (1.2,0)--(2.4,0) (0,1.2)--(0,2.4) (1.2,0)--(1.2,2.4) (2.4,0)--(2.4,2.4);
 \draw[g] (1.2,0)--(2.4,0); \draw[g] (0,1.2)--(0,2.4);
 \node[t] at (0,2.4){$14$}; \node[p] at (1.2,2.4){$0$}; \node[t] at (2.4,2.4){$8$};
 \node[t] at (0,1.2){$13$}; \node[p] at (1.2,1.2){$2$}; \node[p] at (2.4,1.2){$3$};
 \node[t] at (1.2,0){$5$}; \node[t] at (2.4,0){$11$};
\end{scope}
\end{tikzpicture}
\caption{The graphs of Examples~\ref{ex:ladder} (left) and~\ref{ex:external} (right). Targets are shaded. Thick edges are the two-element cliques in the fair families, and the remaining target in each graph is a group by itself.}
\label{fig:cb}
\end{figure}

An extension would have to record how external centers with nested but different neighborhoods act on a partial graph. A single port does not do this, and we have no finite list of states that does.

\section{Verification in Lean 4}\label{sec:lean}

\subsection{Statements}
The formalization uses Lean~4.37.0 and Mathlib~v4.37.0 (commit \lean{b19a33db}). The proof is the module \lean{Vizing.DistanceHereditary}, of about $850$ lines. Fairness and the product argument are in \lean{Vizing.BlockCertificates}, and \lean{Tight} is defined in \lean{Vizing.CactusAndKneser3}. The product is Mathlib's \lean{SimpleGraph.boxProd}. To judge what is proved, a reader has to check \lean{Vizing.gamma} (the minimum size of a dominating set), \lean{Vizing.FairCert.Good} with the definitions \lean{FairIn}, \lean{Sat} and \lean{Cov} it uses, and \lean{Vizing.IsDistanceHereditary} with the four constructors of \lean{Sequence}. Names above that do not begin with \lean{Vizing} are in \lean{Vizing.FairCert.DH}, except for \lean{IsDistanceHereditary}, in \lean{Vizing}, and \lean{Sat}, \lean{Cov} and names beginning with \lean{FairIn}, \lean{Good} or \lean{Tight}, in \lean{Vizing.FairCert}.

The following is the output of \texttt{\#check} and \texttt{\#print axioms} for the main declarations. It is verbatim except that Lean's Unicode symbols for the universal quantifier, $\le$, $\square$ and $\to$ are written in ASCII as \texttt{forall}, \texttt{<=}, \texttt{boxProd} and \texttt{->}, and that line breaks have been adjusted.

{\scriptsize\keepblock
\begin{verbatim}
@Vizing.vizing_distanceHereditary : forall {V : Type u_1} {W : Type u_2} [inst : Fintype V]
  [inst_1 : DecidableEq V] [inst_2 : Fintype W] [inst_3 : DecidableEq W]
  (G : SimpleGraph V) (H : SimpleGraph W) [inst_4 : DecidableRel G.Adj]
  [inst_5 : DecidableRel H.Adj] [inst_6 : DecidableRel (G boxProd H).Adj],
  Vizing.IsDistanceHereditary H -> Vizing.gamma G * Vizing.gamma H <= Vizing.gamma (G boxProd H)
\end{verbatim}
\begin{verbatim}
@Vizing.IsDistanceHereditary.good : forall {W : Type u_1} [inst : Fintype W]
  [inst_1 : DecidableEq W] {H : SimpleGraph W} [inst_2 : DecidableRel H.Adj],
  Vizing.IsDistanceHereditary H -> Vizing.FairCert.Good H Finset.univ
\end{verbatim}
\begin{verbatim}
@Vizing.IsDistanceHereditary.tight : forall {W : Type u_1} [inst : Fintype W]
  [inst_1 : DecidableEq W] {H : SimpleGraph W} [inst_2 : DecidableRel H.Adj],
  Vizing.IsDistanceHereditary H -> Vizing.FairCert.Tight H Finset.univ (Vizing.gamma H)
\end{verbatim}
\begin{verbatim}
'Vizing.vizing_distanceHereditary' depends on axioms: [propext, Classical.choice, Quot.sound]
'Vizing.IsDistanceHereditary.good' depends on axioms: [propext, Classical.choice, Quot.sound]
'Vizing.IsDistanceHereditary.tight' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
}
\noindent These are the standard axioms of Lean and Mathlib. The sources of the library contain no \lean{sorry}, \lean{admit}, \lean{native_decide} or added \lean{axiom}. Disjointness in Theorem~\ref{thm:main}(i) is not a separate clause of \lean{Good}. It follows from fairness by the remark after \eqref{eq:fair}.

\subsection{What is outside Lean}
Outside the formalization are the equivalences cited in Remark~\ref{rem:boundary}, the comparison of \eqref{eq:fair} with the original form of fair reception, the relation to earlier results in the introduction, the two examples in Section~\ref{sec:cb}, and all computer experiments. As a check, the script \lean{codex_round17_dh_cb.py} tested fair families on $3{,}000$ distance-hereditary graphs with $10$ to $30$ vertices and compared $\gamma(G\cp H)$ with $\gamma(G)\gamma(H)$ exactly on $3{,}000$ small products. No violation occurred. Theorem~\ref{thm:main} does not depend on these tests.

\subsection{Reproduction}
The Lean~4 library and verification scripts are available publicly at \url{https://github.com/jameskurz-filecoin/math} (folder \lean{papers/01-vizing-distance-hereditary/} and Lean package \lean{lean/vizing/}). From the root of that repository:\nopagebreak

{\footnotesize\keepblock
\begin{verbatim}
(cd lean/vizing && lake build Vizing.DistanceHereditary)
(cd lean/vizing && lake env lean Vizing/DistanceHereditary.lean)
python3 -B papers/01-vizing-distance-hereditary/verify/check_distance_hereditary.py \
  dh products cb
\end{verbatim}
}
\noindent The second command prints the axiom lists, and the third reruns the randomized experiments. The exhaustive $11$-vertex check (\lean{dh_decomposable_check.cpp}) is also included in the verification folder.

\subsection{Use of AI systems}
This project made extensive use of AI systems, under the direction of the author. Large language models, identified in the project notes as Codex, Claude Opus and Grok, were used to search for proofs, to write Lean code and scripts, and to test and criticize intermediate claims. The six-state proof and its formalization are recorded in a project note by Codex. This manuscript, including the written proofs of the composition lemmas, was drafted with Claude Opus from that note and the Lean source. The author is responsible for its content.

For Theorem~\ref{thm:main}, correctness rests on the Lean kernel, the three standard axioms above, and the match between the formal definitions and the text. The written proof in Section~\ref{sec:six} follows the formal one and can be checked without it. It has not been refereed. The statements outside Lean have had AI-assisted checking only.


\begin{thebibliography}{99}
\bibitem{AharoniBergerZiv2002} R.~Aharoni, E.~Berger, and R.~Ziv, \href{https://doi.org/10.1007/s004930200016}{\emph{A tree version of K\H{o}nig's theorem}}, Combinatorica \textbf{22} (2002), no.~3, 335--343.
\bibitem{AharoniSzabo2009} R.~Aharoni and T.~Szab\'o, \href{https://doi.org/10.1016/j.disc.2008.02.025}{\emph{Vizing's conjecture for chordal graphs}}, Discrete Math.\ \textbf{309} (2009), no.~6, 1766--1768.
\bibitem{BandeltMulder1986} H.-J.~Bandelt and H.~M.~Mulder, \href{https://doi.org/10.1016/0095-8956(86)90043-2}{\emph{Distance-hereditary graphs}}, J.\ Combin.\ Theory Ser.~B \textbf{41} (1986), no.~2, 182--208.
\bibitem{BarcalkinGerman1979} A.~M.~Barcalkin and L.~F.~German, \emph{The external stability number of the Cartesian product of graphs}, Bul.\ Akad.\ \v{S}tiince RSS Moldoven.\ (1979), no.~1, 5--8 (in Russian).
\bibitem{Bresar2015} B.~Bre\v{s}ar, \href{https://doi.org/10.37236/5182}{\emph{Vizing's conjecture for graphs with domination number~$3$ -- a new proof}}, Electron.\ J.\ Combin.\ \textbf{22} (2015), no.~3, Paper~3.38.
\bibitem{BresarEtAl2012} B.~Bre\v{s}ar, P.~Dorbec, W.~Goddard, B.~L.~Hartnell, M.~A.~Henning, S.~Klav\v{z}ar, and D.~F.~Rall, \href{https://doi.org/10.1002/jgt.20565}{\emph{Vizing's conjecture: a survey and recent results}}, J.\ Graph Theory \textbf{69} (2012), no.~1, 46--76.
\bibitem{BresarRall2009} B.~Bre\v{s}ar and D.~F.~Rall, \href{https://doi.org/10.1002/jgt.20366}{\emph{Fair reception and Vizing's conjecture}}, J.\ Graph Theory \textbf{61} (2009), no.~1, 45--54.
\bibitem{ChangEtAl2002} M.-S.~Chang, S.-C.~Wu, G.~J.~Chang, and H.-G.~Yeh, \href{https://doi.org/10.1016/S0166-218X(00)00330-9}{\emph{Domination in distance-hereditary graphs}}, Discrete Appl.\ Math.\ \textbf{116} (2002), no.~1--2, 103--113.
\bibitem{ChauveEtAl2017} C.~Chauve, \'E.~Fusy, and J.~Lumbroso, \href{https://doi.org/10.1137/1.9781611974775.3}{\emph{An exact enumeration of distance-hereditary graphs}}, 2017 Proc.\ Fourteenth Workshop on Analytic Algorithmics and Combinatorics (ANALCO), SIAM, 2017, pp.~31--45.
\bibitem{HartnellRall1995} B.~L.~Hartnell and D.~F.~Rall, \emph{Vizing's conjecture and the one-half argument}, Discuss.\ Math.\ Graph Theory \textbf{15} (1995), no.~2, 205--216.
\bibitem{Krop2016} E.~Krop, \href{https://arxiv.org/abs/1609.08370}{\emph{Vizing's conjecture for cographs}}, preprint, arXiv:1609.08370 (2016).
\bibitem{Sun2004} L.~Sun, \href{https://doi.org/10.1016/j.disc.2003.09.003}{\emph{A result on Vizing's conjecture}}, Discrete Math.\ \textbf{275} (2004), no.~1--3, 363--366.
\bibitem{Vizing1968} V.~G.~Vizing, \emph{Some unsolved problems in graph theory}, Uspekhi Mat.\ Nauk \textbf{23} (1968), no.~6, 117--134 (in Russian).
\end{thebibliography}
\end{document}